\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
 pdftitle={A candidate proof of Boyd's conductor 195 Mahler measure identity},
 pdfauthor={Huimin Zheng},pdfkeywords={Boyd conjecture, Mahler measure, conductor 195, synthetic arithmetic cohomology, K2, elliptic regulator},pdfsubject={Mahler measure, elliptic regulators and synthetic arithmetic cohomology}]{hyperref}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}

\newcommand{\OO}{\mathcal O}
\newcommand{\dd}{\mathrm d}

\DeclareMathOperator{\SL}{SL}

\DeclareMathOperator{\Pic}{Pic}

\DeclareMathOperator{\den}{den}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{remark}

\numberwithin{equation}{section}
\title{\bfseries A candidate proof of Boyd's conductor \(195\)\\ Mahler measure identity}
\author{Huimin Zheng}
\date{31 December 2026\\[3pt]\small\textsc{For independent review}}
\begin{document}
\maketitle
\begin{abstract}
We study Boyd's prediction $m(9+x+x^{-1}+y+y^{-1})=L'(E,0)/2$ for the elliptic curve $E:V^2=X(X^2+73X+16)$ of conductor 195. A degree-six trace, corrected by a constant symbol and a tangent line, produces a target with the desired real normalization. For the Boyd family with integer parameter $k\ge6$ we compute the mod-two ordinary class of the coordinate symbol. Its image modulo torsion is primitive at two exactly when neither $k-4$ nor $k+4$ is a square. A separate certificate at 277 detects the class modulo three. We adapt the seven-dimensional path argument for conductor 231. Under the stated comparison, section and interpolation hypotheses from synthetic arithmetic cohomology, the ratio of $L'(E,0)$ to twice the Mahler measure is rational with denominator below $2^{28300}$. A rigorous real enclosure then gives the proposed identity.
\end{abstract}
\noindent\textbf{Status and use of AI.}
OpenAI Codex and its subagents developed the arguments, searched for references, drafted the text, wrote the computational checks and conducted internal review. There has been no human verification of the proof, external peer review or formal verification. The main dependencies appear in Sections~\ref{sec:compare} and~\ref{sec:transfer}. The \href{https://github.com/huiminZheng-collab/boyd-conductor-195-mahler-measure}{repository} contains the computational checks and the interval transcript.

\section{Three conductors in Boyd's family}
For \(P_k=k+x+x^{-1}+y+y^{-1}\) let
\[
 m(P_k)=\int_0^1\int_0^1\log|P_k(e^{2\pi i u},e^{2\pi i v})|\,\dd u\,\dd v .
\]
The smooth completion of \(P_k=0\) for \(k>4\) can be written
\[
 E_k:\quad V^2=X(X^2+(k^2-8)X+16),\qquad
 X=-4xy,\quad V=4(x-y)(1+xy).
\]
Set \(E=E_9\), \(\mu=m(P_9)\), \(\xi=\{x,y\}\) and \(\lambda=L'(E,0)/(2\mu)\). We have \(\mu\ge\log 5\). The predictions for \(k=6,7,9\) all have \(m(P_k)/L'(E_k,0)=1/2\) in the convention of \cite[Table 1]{Rogers}. See also Boyd's original tables \cite{Boyd}.

\begin{theorem}[Proposed comparison]\label{thm:main}
Assume Hypotheses~\ref{hyp:comparison} and~\ref{hyp:transfer}. Then \(\lambda\in\Q\) and
\[
                     \den(\lambda)<2^{28300}<10^{8520}.
\]
Together with the independent interval estimate in Section~\ref{sec:interval}, this gives
\[
             m(P_9)=\tfrac12L'(E,0)=\frac{195}{8\pi^2}L(E,2).
\]
\end{theorem}
The two inputs concern the comparison of realizations and the use of a common diagram of sections. We keep them explicit because a theorem on distinct endpoints and dyadic moduli alone would not justify their use here. The computations of the symbol classes and local conditions can be read separately.

\paragraph{Why the direct modular-unit calculation stops.}
If a map of degree \(d\) from \(X_0(N)\) to an elliptic curve is unramified at every cusp and pulls back a nonconstant rational function to a modular unit, at least \(2d\) cusps are required. Indeed a zero and a pole have disjoint complete fibres. At squarefree level the Atkin--Lehner operators act transitively on cusps, and the differential attached to a normalized newform has nonzero leading differential there. Thus the cusp hypothesis holds for the parametrizations used at 231 and 195.
\[
\begin{array}{c|c|c|c|c}
 k& N & d&\#\text{cusps}&2d\\\hline
 6&120&8&16&16\\
 7&231&20&8&40\\
 9&195&24&8&48
\end{array}
\]
At level 120 the function \(xy\) pulls back to a modular unit \cite{Z120}. The degree-twenty parametrization of \cite{Z231} and the degree-twenty-four map below cannot work that way. For 195 all three Atkin--Lehner signs are negative. Two nonconstant sign characters with this product have complementary negative supports, one of size one. This character introduces a scaling constant. We retain it in the descent of the symbol.

\subsection{An isolated splitting pattern}
The reason to separate this case from conductor 231 persists over the whole odd family.

\begin{proposition}\label{prop:odd}
Among odd integers \(k\ge7\), \(k=9\) is the unique parameter with exactly three primes of bad reduction, all split multiplicative. When there are three bad primes and the functional equation has sign \(+1\), every other such parameter has one split and two nonsplit multiplicative primes.
\end{proposition}
\begin{proof}
The integral equation \(b^2+ab=a^3+((k^2-9)/4)a^2+a\) has discriminant \(k^2(k^2-16)\), odd. The integers \(k-4,k,k+4\) are pairwise coprime and exceed one. At odd primes dividing \(k\) the reduced cubic in the \(X,V\) coordinates is \(X(X-4)^2\). At those dividing \(k^2-16\) it is \(X(X+4)^2\). The singularities are nodes, with tangent slopes of square \(4\) and \(-4\), respectively. Thus the curve is semistable, and the middle primes split while an end prime splits exactly when it is \(1\bmod4\).

If there are just three bad primes then each of the three integers is a prime power. Exactly one is divisible by 3. If all split, 3 must divide the middle integer, so \(k=3^m\). Both end primes are \(1\bmod4\), forcing \(m\) even. But \(k-4=(3^{m/2}-2)(3^{m/2}+2)\) is a prime power and the two factors are coprime. The first must equal 1. This gives \(k=9\), which works. Finally the global sign is \((-1)^{1+\#\{\text{split primes}\}}\), proving the last assertion.
\end{proof}

\paragraph{Conventions.}
The model in Section~\ref{sec:trace195} is \href{https://www.lmfdb.org/EllipticCurve/Q/195/a/6}{LMFDB 195.a6} (Cremona 195a1). We use additive notation for Milnor \(K_2\). The ordinary integral class \(z_{c,\ell}\) belongs to
\[
 H_\ell=H^1(\Q,T_\ell E(1)),\qquad T_\ell E(1)=H^1(\bar E,\Z_\ell(2)).
\]
We also write \(x_E,y_E\) for the original units to distinguish them from analytic variables. A bar on a variety denotes extension to an algebraic closure. The argument shared with \cite{Z231} is recalled with explicit inputs in Section~\ref{sec:transfer}. The degree-six trace, the two-adic tests and the residual certificate are developed here. We use the regulator method of \cite{Mellit} and the Selmer framework of \cite{DGJK}.
\section{The degree-six trace and its real regulator}
\label{sec:trace195}
We construct a symbol class \(T\) on the conductor \(195\) curve with
\[
                         R_E(T)=L'(E,0)/2.
\]
The construction and the normalization do not use a predicted ratio of the Mahler measure to this derivative.

\subsection{Periods and the modular map}
Set \(N=195\), \(X_N=X_0(N)\) and
\[
 E:\ V^2=X(X^2+73X+16),\qquad
 X=-4xy,\quad V=4(x-y)(1+xy).
\]
These formulas identify the completion of \(9+x+x^{-1}+y+y^{-1}=0\)
with \(E\). For the inverse, recover \(xy\) from \(X\), then use
\((x+y)(1+xy)=-9xy\) and the formula for \(V\).
A minimal equation is \(b_0^2+a_0b_0=a_0^3+18a_0^2+a_0\), with
\(X=4a_0,\ V=4(2b_0+a_0)\) and discriminant \(5265=3^4\cdot5\cdot13\). Thus
\[
 \omega_E=dX/V=d\log x/(y-y^{-1})
\]
is a N\'eron differential. Write \(\Omega^+,i\Omega^-\) for the positive
real and positive imaginary primitive periods. They form an oriented
basis since the cubic has three real roots. For the cycle \(\gamma^-\)
of period \(i\Omega^-\), use
\[
 2\pi R_E(\{g,h\})=\int_{\gamma^-}\eta_2(g,h),\qquad
 \eta_2(g,h)=\log|g|\,d\arg h-\log|h|\,d\arg g .
\]
We integrate sums with trivial absolute tame symbols, moving the cycle
off their supports. The simple closed curve \(x=e^{-i\theta},\ y<-1\),
\(0\le\theta\le2\pi\), has positive imaginary differential and is
nontrivial, hence primitive. Jensen's formula gives
\(R_E(\xi)=m(9+x+x^{-1}+y+y^{-1})\) for \(\xi=\{x,y\}\).

Write \(f=\sum_{n\ge1}a_nq^n\), \(q=e^{2\pi i\tau}\), for the normalized
newform of \(E\), and \(\omega_f=2\pi i f\,d\tau\).
We have \(a_3=a_5=a_{13}=1\). Thus \(W_3,W_5,W_{13}\) all act on \(f\)
by \(-1\), and the functional equation has sign \(+1\).
We give the details of the modular degree and period ratios to fix
the integer multiplying the trace.

The exact modular-symbol computation in \texttt{replay/target.gp}
uses the \href{https://pari.math.u-bordeaux.fr/dochtml/html/Modular_symbols.html}{PARI modular-symbol conventions}.
Intersecting the \(T_2,T_3\) eigenspaces with eigenvalues \(a_2,a_3\)
in the full weight-two space gives dimensions \(57,10,2\) successively.
The two star eigenvectors in the script give a basis of the lattice
of classes integral on absolute cycles, by the determinant test against
\texttt{mslattice}. Their absolute intersection is \(24\). Evaluation
on the paths from \(\infty\) to \(16/N,8/N\), and then to \(0\), gives
\[
         M=\begin{pmatrix}1&2\\0&-1\end{pmatrix},
         \qquad (1/2,0).
\]
The first two paths are loops and generate the period image, by
unimodularity. The real and imaginary parts of the integration symbol
for \(\omega_f\) span the two respective star lines.

For \(a_\pm=(9\pm\sqrt{65})/2\), the roots of the cubic are
\(0,-a_-^2,-a_+^2\), giving
\[
 \Omega^+=\frac{2\pi}{\operatorname{AGM}(a_+,a_-)},\qquad
 \Omega^-=\frac{2\pi}{\operatorname{AGM}(a_+,\sqrt{a_+^2-a_-^2})}.
\]
For \(hd\equiv1\bmod N\) the period to \(h/N\) is
\[
 \sum_{n\ge1}\frac{a_n}{n}r^n
 \left(e^{2\pi i nh/N}-e^{-2\pi i nd/N}\right),\qquad r=e^{-2\pi/N}.
\]
Indeed one splits at \((h+i)/N\) and transforms the second part by
the inverse of the matrix with rows \((h,(hd-1)/N),(N,d)\).
The bound \(|a_n|\le2n\) gives tail \(4r^{1401}/(1-r)\) after 1400 terms.
Dividing real and imaginary components by \(\Omega^+,\Omega^-\),
respectively, gives a matrix \(P\) differing entrywise from \(M\)
by less than \(10^{-14}\), by the interval check in \texttt{replay/target.py}.

Take a least-degree rational parametrization \(\phi:X_N\to E\) with
\(\phi(\infty)=O\) and sign chosen so that \(\phi^*\omega_E=c\omega_f\)
with \(c>0\). We use
\href{https://arxiv.org/pdf/1911.09446v3\#page=2}{Manin constant integrality and optimal factorization}.
The optimal quotient has connected kernel. The subsequent isogeny has
cyclic kernel, since a noncyclic kernel would contain the full torsion
of some prime order and allow removal of a multiplication map.
Thus \(c\) is an integer and \(cP\) is integral with cyclic cokernel
of order at most 163 by the
\href{https://arxiv.org/pdf/1509.00528\#page=8}{Mazur--Kenku classification, Theorem 4.4}.
The determinant gives \(c\le12\), so integrality gives \(cP=cM\).
Cyclicity then gives \(c=1\). The intersection and the path to zero yield
\[
 \deg\phi=24,\quad \phi^*\omega_E=\omega_f,\quad
 L(f,1)=\Omega^+/2,\quad \phi(0)=P_2=(0,0),
\]
where \(P_2\) is the only nonzero rational point of order two.

\subsection{Descent and horizontal residues}
Let \(\eta_j=\eta(j\tau)\). Extend the following sign vectors
multiplicatively to divisors of \(N\), in prime order \(3,5,13\).
\[
 \alpha=(+,-,-),\qquad\beta=(-,+,+),\qquad
 \delta=\alpha\beta=(-,-,-).
\]
Put
\[
 a=\frac{\eta_1\eta_{65}}{\eta_5\eta_{13}},\quad
 b=a(3\tau),\quad u=ab,\quad D=a/b,\quad
 v_0=\prod_{j\mid65}\frac{\eta_j}{\eta_{3j}},\quad v=v_0/3 .
\]
The \href{https://arxiv.org/abs/1611.08969}{eta-quotient criterion (Theorems 2.4--2.5)}
gives rational modular units \(a\) at level 65 and \(u,v_0,D\)
at level \(N\). Their orders at infinity are \(2,8,-7,-4\) and
their leading coefficients are one. The three latter exponent
vectors are \(\alpha,\beta,\delta\). The two mod-24 congruences
and the square condition are checked in \texttt{replay/target.py}.

We need exact multipliers. At level \(n\) choose
\(W_Q=\left(\begin{smallmatrix}Q&B\\ n&Qd\end{smallmatrix}\right)\),
\(Qd-Bn/Q=1\). Put \(g=(j,Q),\ j'=Qj/g^2\). Then \(jW_Q\tau\)
is the transform of \(j'\tau\) by
\[
 \begin{pmatrix}A&B'\\ C'&D'\end{pmatrix}
 =\begin{pmatrix}g&jB/g\\n/(gj')&Qd/g\end{pmatrix}\in
 \mathrm{SL}_2(\mathbb Z).
\]
By \href{https://dlmf.nist.gov/23.18}{DLMF 23.18.5--6}, the phase
in units of \(\pi\), after extracting
\(((n\tau+Qd)/g)^{1/2}\), is
\((A+D')/(12C')-s(D',C')-1/4\), with \(s\) the Dedekind sum.
For \(d\) the least positive inverse modulo \(n/Q\) (use 1 if \(Q=n\)),
the weighted phases for \(Q=1,3,5,13,15,39,65,195\) are
\[
\begin{array}{c|rrrrrrrr}
 u&-16&0&-6&-8&-8&-10&16&32\\
 v_0&-14&0&-6&-8&6&8&-14&0\\
 D&-8&0&0&2&-6&-8&-8&0 .
\end{array}
\]
The residual positive factor is one except for \(v_0\) when \(3\mid Q\),
where it is 9. Thus
\[
 u\circ W_Q=u^{\alpha_Q},\qquad
 v\circ W_Q=v^{\beta_Q},\qquad D\circ W_Q=D^{\delta_Q}.
\]
At level 65 the phases of \(a\) for \(Q=1,5,13,65\) are
\(-4,-3,-1,8\). The same \(W_5,W_{13}\) at level 195 induce
the corresponding maps on the level 65 coordinate, hence take \(a\)
to \(-1/a\). Also \(W_3\) interchanges \(a,b\) since its argument
is a \(\Gamma_0(65)\)-transform of \(3\tau\).

Let \(H=\langle W_{65},W_{39}\rangle=\{1,W_{65},W_{39},W_{15}\}\).
The two generators have representatives
\(\left(\begin{smallmatrix}65&-22\\195&-65\end{smallmatrix}\right)\)
and \(\left(\begin{smallmatrix}39&-8\\195&-39\end{smallmatrix}\right)\).
Both have fixed points in the upper half-plane and preserve
\(\omega_f\). The maps \(\phi\circ W_Q-\phi\) for the generators
are constant, hence zero. We obtain
\[
 X_N\longrightarrow Y=X_N/\langle W_{65}\rangle
 \xrightarrow{\rho} C=X_N/H \xrightarrow{\pi} E,\qquad \deg\pi=6 .
\]
In Milnor \(K_2\) of the respective function fields define
\[
 S=\rho_*\{-u,1+v\}+2\{3,D\},\qquad
 T=\pi_*S+\{-1,V-9X\}.
\]
Here \(u,v\) descend to \(Y\), and \(D\) to \(C\). Pushforward
means the transfer of the whole symbol. The involution of \(Y/C\)
inverts both \(u,v\), so the pullback of \(S\) to \(Y\) is
\[
 \{-u,1+v\}+\{-u^{-1},1+1/v\}+2\{3,D\}
 =\{-u,v\}+2\{3,D\}=:\Xi .
\]
We use the same name for its pullback to \(X_N\).

Use \(\partial\{g,h\}=(-1)^{rs}g^s/h^r\) in the residue field
for orders \(r,s\). Away from cusps, pullback proves triviality of
the residues of \(S\) wherever \(\rho\) is unramified. Above a branch
point of \(\rho\) take a geometric lift to \(X_N\). It is fixed by
\(W_{39}\) or \(W_{15}\), hence satisfies \(a=-1/b\). Consequently
\(-u=1\) there, so the transferred symbol has trivial residue even at
a zero of \(1+v\). This handles the possible order-two ambiguity at
ramification.

The eight cusps are permuted freely and transitively by the
Atkin--Lehner group. They give two rational cusps on \(C\), represented
by \(\infty,0\), with no ramification in \(X_N/C\).
At \(W_Q\infty\) put \(A=\alpha_Q,B=\beta_Q\). The leading terms
of \(-u,v,D\) are \(-q^{8A},3^{-B}q^{-7B},q^{-4AB}\) in the
transported parameter. The tame symbol of \(\Xi\) is
\(-3^{8AB}3^{-8AB}=-1\). Transfer from \(C\) therefore leaves
one minus sign at each of \(O,P_2\). Since
\[
 X(X^2+73X+16)-(9X)^2=X(X-4)^2,\qquad
 \operatorname{div}(V-9X)=2[(4,36)]+[P_2]-3[O],
\]
the last term in \(T\) removes both signs. All horizontal tame
symbols of \(T\) are one.

\subsection{Vertical residues}
We prove finite order of the tame symbols of \(\Xi\) for every
discrete valuation \(w\) of \(\mathbb Q(X_N)\) nontrivial on
\(\mathbb Q\), normalized to have value group \(\mathbb Z\).
Use the functions
\[
 B=v_0,\qquad B'=9/B,\qquad H_0=B+B',\qquad r=1/H_0.
\]
The poles of \(H_0\) are exactly the eight cusps, all of order 7 with
leading coefficient one. In particular its degree is 56.

Suppose \(F\) has poles only at cusps and integral Laurent expansions
there. Its multiplication characteristic polynomial over
\(\mathbb Q(H_0)\) has coefficients in \(\mathbb Z[H_0]\). Indeed
regularity over the finite line puts the coefficients in
\(\mathbb Q[H_0]\). At infinity we have
\(r=q^7(1+q\mathbb Z[[q]])\) in every transported coordinate.
Each \(\mathbb Z[[q]]\) is free over \(\mathbb Z[[r]]\) on
\(1,q,\ldots,q^6\), by successively canceling lowest powers. On
inverting \(r\), take the product of the eight multiplication
characteristic polynomials. It equals the global polynomial over
\(\mathbb Q((r))\) by completion at the poles, proving integrality.
If every Laurent expansion is divisible by 3, all nonleading
coefficients are divisible by 3. We also need a version local at
infinity. If a function is regular with integral expansions at the
cusps, all with constant term \(c_0\), and its only other poles lie
over \(H_0=0\), its characteristic polynomial belongs to
\(\mathbb Z[r][Z]\) and reduces to \((Z-c_0)^{56}\) modulo \(r\).
Indeed at each cusp multiplication modulo \(r\) equals \(c_0\)
plus a nilpotent map.

If \(w(H_0)\ge0\), applying the first assertion to
\(u^{\pm1},D^{\pm1},B,B'\) gives units \(u,D\) and integral \(B,B'\).
For \(w(3)=0\) all slots are units. Suppose \(e=w(3)>0\).
The functions
\[
             B(uD^2-1),\qquad B'(uD^{-2}-1)
\]
have expansions divisible by 3 at all cusps. Indeed
\(uD^2=a^3/b\equiv1\bmod3\) at infinity by the Frobenius congruence.
Where \(3\nmid Q\), the factor \(uD^2\) stays fixed or inverts,
and \(B'\) carries a factor 9. Where \(3\mid Q\), the two roles
interchange. Both functions therefore reduce to zero at \(w\).
If \(B\) is a unit, \(w(v)=-e\), and
\(\partial\Xi=(-u)^{-e}D^{-2e}=(-1)^e\). If \(B'\) is a unit,
\(w(v)=e\) and the same sign results. Otherwise \(H_0\) reduces
to zero and the unit residues of \(u,D\) are algebraic over
\(\mathbb F_3\) by the integral equations. This gives finite order.

For \(w(H_0)<0\) put
\[
 U=u+u^{-1},\quad W=D+D^{-1},\quad
 J=(u-u^{-1})(B-B')(D-D^{-1}).
\]
Since \(\alpha\beta\delta=1\), their leading terms at every cusp are
\(q^{-8},q^{-4},-q^{-19}\). The assertion local at infinity applied
to \(U^7/H_0^8,W^7/H_0^4,J^7/H_0^{19}\) gives unit residues
\(1,1,-1\), respectively. Put \(l=-w(H_0)/7\), a positive integer
by \(7w(U)=8w(H_0)\). We may arrange \(w(u)=8l,\ w(B)=-7l\) by
transporting \(w\) under an Atkin--Lehner element, since the signs
\(\alpha,\beta\) are independent and \(\Xi\) transforms by \(\delta\).
Then \(u^7 B^8\) has residue one. Also \(w(D)=\pm4l\).
If \(e=w(3)>0\), the residue characteristic is three and
\((J/(U H_0 W))^7\) reduces to \(-1\). Its first two signed factors
reduce to \(-1,1\), forcing the last to reduce to \(1\). Hence
\(w(D)=-4l\) and \((uD^2)^7\) has residue one. Up to sign the tame
symbol is the residue of
\[
             (u^7 B^8)^{-l}(uD^2)^{-e}\,3^{8l+2w(D)} .
\]
For \(e>0\) the exponent of 3 vanishes. For \(e=0\) the power of 3
has finite order in the prime field. This proves the claim in both
cases.

Under restriction the tame symbol maps to its ramification-index
power, and transfer takes the product of residue-field norms. Thus
finite order descends to \(S\) and passes to \(T\), whose tangent
correction is torsion. On a regular proper model the rational Quillen
coniveau spectral sequence now gives a rational \(K_2\) lift.
Indeed the first differential is the collection of tame symbols,
and the next target is a subquotient of the sum of \(K_1\)'s of
finite residue fields. There are no higher targets. For the ordinary
integral classes one instead takes Kummer cups and transfers on a
common open set, deleting branch values as well. Trivial horizontal
residues give the compact integral lift by localization. The degree-zero
boundary module injects on first Galois cohomology into the full
residue module because the degree quotient \(\mathbb Z_\ell(1)\)
has no invariants. The boundary module itself has no invariants,
giving uniqueness.

\subsection{The real pairing}
We adapt the unfolding of
\href{https://arxiv.org/pdf/1207.4722v1\#page=11}{Mellit, Section 3}.
Write \(\tau=s_1+is_2\), \(dA=ds_1\,ds_2\), and let
\(\mathcal E(\tau,s)\) be the full-level Eisenstein series with
leading term \(s_2^s\). Set
\[
 F(\tau,s)=\sum_{j\mid N}\alpha_j\mathcal E(j\tau,s),\qquad
 B_v=(2\pi i)^{-1}v'/v,\qquad C(s)=\prod_{p\mid N}(1+\alpha_p p^s).
\]
The pole and the height constants in the Kronecker limit formula
cancel by \(\sum\alpha_j=\sum\alpha_j\log j=0\), so
\(F(\tau,1)=-12\log|u|/\pi\).
At \(W_Q\infty\) the coefficient of \(s_2^s\) is \(\alpha_Q C(s)\)
by the same transformation \(j\mapsto j'\). Thus \(F\) is the sum
of the eight cusp Eisenstein series weighted by these coefficients.
For real \(s>1\) the difference is square integrable with negative
eigenvalue for the nonnegative Laplacian, hence vanishes.

The positive Fourier coefficients of \(B_v\) are
\(-\sum_{j\mid(n,N)}\beta_j j\,\sigma_1(n/j)\).
All eight unfolded strips contribute equally by
\(\alpha_Q\beta_Q\delta_Q=1\). With \(Z=p^{-s-1}\), the good Euler
factor of the resulting Dirichlet series after removing the overall
minus sign is
\[
 \frac{1-p^2 Z^2}
 {(1-a_p Z+p Z^2)(1-a_p pZ+p^3 Z^2)}.
\]
At \(p\mid N\), since \(a_p=1\), the numerator becomes
\(1+\beta_p p Z=1-\alpha_p p^{-s}\), over
\((1-Z)(1-pZ)\). The correction including the corresponding factor
of \(C(s)\) is
\[
 \frac{(1+\alpha_p p^s)(1-\alpha_p p^{-s})}{1-p^{-2s}}
   =\alpha_p p^s .
\]
Since \(\prod_{p\mid N}\alpha_p=1\), unfolding first for \(s\)
large and continuing to 1 gives
\[
 \int_{X_N} F B_v\overline f\,dA
 =-\frac{8\Gamma(s+1)N^s}{(4\pi)^{s+1}}
       \frac{L(f,s)L(f,s+1)}{\zeta(2s)}.
\]
Thus
\[
 I:=\int_{X_N}\log|u| B_v\overline f\,dA
 =\frac{N L(f,1)L(f,2)}{4\pi^3}.
\]
The constant symbol contributes zero since
\(d\arg D\wedge\overline{\omega_f}
=-i\,d\log|D|\wedge\overline{\omega_f}\) is exact off the cusps.
The same identity and integration by parts give
\[
 \int_{X_N}\eta_2(\Xi)\wedge\overline{\omega_f}=-8\pi^2 I.
\]
Boundary integrals tend to zero by cusp decay. By transfer and the
bilinear relation on the oriented real and imaginary cycles, the
left side is \(-2\pi\Omega^+ R_E(\phi_*\Xi)\). Indeed the regulator
form is odd under complex conjugation and all peripheral integrals
vanish because the tame symbols have absolute value one.
The functional equation gives \(L'(E,0)=NL(f,2)/(4\pi^2)\), whence
\[
 R_E(\phi_*\Xi)=4\frac{L(f,1)}{\Omega^+}L'(E,0)=2L'(E,0).
\]
The pullback of \(S\) to \(X_N\) has transfer \(4S\) back to \(C\),
and the tangent symbol has zero real regulator. Hence
\(4R_E(T)=2L'(E,0)\), as required.

\section{A mod-two formula on the Boyd family and a Selmer calculation}
\label{sec:selmer195}
The two arguments in this section use ordinary Galois cohomology.
For background on integral regulator maps and the dual Selmer
calculation for a related family, see
\href{https://arxiv.org/html/2605.11100v1}{Dummigan, Golyshev, de Jeu
and Kerr, arXiv:2605.11100v1, \S\S7, 9--11}.
We compute the integral class on the original curve. We use a
two-isogeny only to compare dimensions of rational Selmer groups.

\subsection{The compact class}

For integers \(k\ge6\) put
\[
 E_k:\ V^2=X\bigl(X^2+(k^2-8)X+16\bigr),\qquad x+x^{-1}+y+y^{-1}=-k .
\]
The coordinates are related by
\[
 X=-4xy,\qquad V=4(x-y)(1+xy).
\]
Write \(U_k\) for the open curve, \(O\) for the origin of \(E_k\),
\(P=(0,0)\), \(R=(4,4k)\), and \(\xi=\{x,y\}\).
Let \(\chi_s\) be the additive quadratic character of a rational
square class \(s\), with values in \(\mathbf F_2\).
Set \(T=H^1(\overline E_k,\mathbf Z_2(2))=T_2E_k(1)\) and
\(M=H^1(\mathbf Q,T)\). The bar on a cohomology class denotes
reduction modulo two, identifying \(T/2T=E_k[2]\).

\medskip\noindent
\textbf{Primitivity criterion.}
For the ordinary integral edge class one has
\[
 \overline{z_\xi}=\chi_{-(k+4)}P=\chi_{-(k-4)}P
 \quad\text{in }H^1(\mathbf Q,E_k[2]).
\]
Its image in \(M/M_{\rm tors}\) is indivisible by two if and only
if neither \(k+4\) nor \(k-4\) is a square. In particular this holds
for \(k=9\).

\begin{proof}
Write \(z=-xy,\ a=1+x/y,\ c=\{a,x\}\).
The equations \(1-a=x^2/z\) and \((1-z)a=-kx\) give
\[
 \xi=\{x,z\}=\{a,z\}-\{-k,z\}=2c-\{-k,z\}.
\]
These identities hold for the unit Kummer cups on \(U_k\) at every
level \(2^j\), \(j\ge1\). Indeed, in the finite \'etale algebra
\(w^{2^j}=u\) the norms of \(1-w,w\) are \(1-u,-u\). The projection
formula gives the required relations when the displayed norms are
units. In the order \(P,-R,R,O\) the tame symbols are calculated
from \((x+y)(1+xy)=-kxy\) as follows, using
\(\partial\{f,g\}=(-1)^{ij}f^j/g^i\) for orders \(i,j\).
\[
\begin{array}{c|rrrr}
 &P&-R&R&O\\ \hline
 (\operatorname{ord}x,\operatorname{ord}y)&(1,1)&(1,-1)&(-1,1)&(-1,-1)\\
 \text{leading term of }a&-kx&1&-x^2&k/x\\
 \partial c&k&1&-1&-1/k
\end{array}
\]
In particular \(\operatorname{div}(z)=2[P]-2[O]\) and all tame
symbols of \(\xi\) equal one.

For \(G=G_{\mathbf Q}\), put \(T_U=H^1(\overline U_k,\mathbf Z_2(2))\).
Geometric localization gives free modules in the exact sequence
\[
 0\longrightarrow T\longrightarrow T_U
 \xrightarrow{\partial} C
 =\operatorname{Div}^{0}_{\{P,-R,R,O\}}\otimes\mathbf Z_2(1)
 \longrightarrow0.
\]
The edge of a cup on the open curve is obtained by
Hochschild--Serre at finite levels and inverse limit. Here geometric
degree two vanishes, and the geometric degree-one modules at finite
levels are finite, so the inverse systems of invariants satisfy
Mittag--Leffler. Localization is compatible with this edge. In local
parameters the residue of a unit pair is the Kummer class of the
displayed tame symbol, using the convention that a constant in the
first slot contributes its Kummer cocycle times the geometric class
of the second slot. The degree-zero inclusion splits at \(O\) and
\(C^G=0\). Consequently the open edge of \(\xi\) comes from a unique
class \(z_\xi\) in \(M\).

Let \(L_z\in H^1(\overline U_k,\mathbf Z_2(1))^G\) be the geometric
Kummer class and let \(K_g\) be a Kummer cocycle of \(-k\).
For a compatible generator \(e\) of \(\mathbf Z_2(1)\) set
\(d=([R]-[P])e\). The tame row for \(c\), divided componentwise by
\((-k,1,1,-1/k)\), is \((-1,1,-1,1)\).
A Kummer cocycle of \(-1\) is \((ge-e)/2\). Thus an edge
representative \(b_g\) of \(c\) may be chosen with
\[
 \partial b_g=([P]-[O])K_g+(gd-d)/2 .
\]
Indeed, an adjustment by a coboundary in \(C\) lifts to \(T_U\).
For a lift \(\widetilde d\) of \(d\), the cocycle
\[
       2b_g-K_g L_z-(g\widetilde d-\widetilde d)
\]
takes values in \(T\) and represents \(z_\xi\).

Modulo two the class \(L_z\) lifts to \(P\) by the half-divisor
of \(z\). The connecting class of \(d\bmod 2\) in the reduced
localization sequence is the usual Kummer class
\(\kappa_2(R-P)\). To see this, choose a geometric degree-zero
divisor \(D_0\) and a function \(h\) with
\(\operatorname{div}(h)=[R]-[P]-2D_0\). Such a choice exists by
divisibility of the geometric Jacobian. The square-root cover of
\(h\) is unramified on the open curve and has the specified
boundary. The half-divisor of \(gh/h\) is \(D_0-gD_0\), giving
the assertion under geometric Kummer theory. As \(2R=P\), we have
\[
        \overline{z_\xi}=\chi_{-k}P+\kappa_2(R).
\]
This correction matters even though the open cup becomes divisible
by two after subtracting a torsion symbol for square \(k\).

For \(\epsilon=\pm1\) intersect the line \(V=(k+2\epsilon)X-8\epsilon\)
with \(E_k\). Besides \(R\), the two points have abscissas satisfying
\[
 X^2-(8+4\epsilon k)X+16=0 .
\]
They differ by \(P\), since translation by \(P\) is
\((X,V)\mapsto(16/X,-16V/X^2)\). Either point \(Z\) satisfies
\(2Z=-R-P=R\) by the chord law. The discriminant is
\(16k(k+4\epsilon)\), so
\(\kappa_2(R)=\chi_{k(k+4\epsilon)}P\).
This proves the formula.

For \(k\ge6\) the number \(k^2-16\) is nonsquare, as is seen by
factoring a difference of squares equal to 16. The other two
nonzero points of \(E_k[2]\) are conjugate over
\(\mathbf Q(\sqrt{k^2-16})\). The sequence with submodule
\(\langle P\rangle\) and quotient \(\mathbf F_2\) shows that
\(\chi_sP\) vanishes precisely for square classes \(1,k^2-16\).
Also \(E_k[2^\infty](1)^G=\langle P\rangle\). In fact the four
halves of \(P\) have coordinates \((4,\pm4k)\) and
\((-4,\pm4\sqrt{k^2-16})\), all real, so twisted conjugation
excludes an invariant of order four. By the sequence for
\(T\subset T\otimes\mathbf Q_2\), the torsion in \(M\) is generated
by the connecting image of \(P\). Its reduction is \(\chi_{-1}P\).
compute the twisted connecting cocycle modulo four using the
rational half \(R\) and the cyclotomic character modulo four.
As both \(1,k^2-16\) are positive, neither this reduced class nor
\(\overline{z_\xi}\) vanishes. By the injection
\(M/2M\hookrightarrow H^1(\mathbf Q,E_k[2])\), divisibility modulo
torsion is therefore equivalent to \(\chi_{k+4}P=0\), as claimed.
\end{proof}

\subsection{The rational Selmer dimension at conductor 195}

\noindent\textbf{Dimension calculation.}
For \(E=E_9\),
\[
                 \dim_{\mathbf Q_2} H_f^1(\mathbf Q,V_2E(1))=1 .
\]

\begin{proof}
The quotient of \(E\) by \((0,0)\) has cubic roots \(0,81,65\).
Translating by 81 and rescaling gives
\[
 F:\ y^2=x(x+1)(x+v^2),\qquad v=4/9.
\]
Put \(D=V_2F(-1)\), \(A=F[2^\infty](-1)\). For \(A\) use the local
images of the Bloch--Kato finite conditions on \(D\), including
zero at infinity. We adapt the two-descent of the work cited above,
\S7, to the rational parameter \(4/9\).

Now write \(P_0=(0,0),Q_0=(-1,0)\) on \(F\). Each element of
\(H_f^1(\mathbf Q,A)[2]\) lifts to a cocycle
\[
       \chi_dP_0+\chi_e Q_0\quad\text{in }A[2],
\]
with \(d,e\) signed squarefree integers. Inertia at odd good primes
acts trivially on \(A\), so only \(2,3,5,13\) may divide \(de\).
At infinity the twisted coboundary has values in the identity
component of \(F(\mathbf R)\), since the image of one plus ordinary
conjugation on \(F(\mathbf C)\) is connected. Thus \(e>0\).

The odd-prime model \(y^2=x(x+16)(x+81)\) has split multiplicative
reduction of types \(I_8,I_2,I_2\) at \(3,5,13\), respectively.
Indeed the valuations of \(16\cdot16^2\cdot81^2\cdot65^2\) give
these indices and the tangent cones split (the double root is
zero at 3 and \(-16\) at 5 and 13).
The Tate sequence after twisting is
\[
 0\longrightarrow\mathbf Q_2/\mathbf Z_2\longrightarrow A
 \longrightarrow(\mathbf Q_2/\mathbf Z_2)(-1)\longrightarrow0 .
\]
The finite rational classes are unramified and have representatives
in the inertia-fixed line \(D^I=\mathbf Q_2\). Thus locally in \(A\)
we can write
\[
      \chi_d(g)P_0+\chi_e(g)Q_0=\beta_g+gY-Y
\]
with \(\beta\) unramified and torus-valued.

At \(p=5,13\), \(P_0\) is smooth and \(Q_0\) reduces to the node,
so only the second term on the left projects nontrivially to the
exponent quotient. Since \(2Y\) is inertia-invariant, its projection
is killed by the Tate parameter valuation 2. Indeed for a parameter
\(q\), over the maximal unramified extension the unit part of \(q\)
has all its \(2\)-power roots, while \(q^{a/2^j}\) is fixed modulo
\(q^{\mathbf Z}\) by inertia only if \(2^j\mid a\,\operatorname{ord}_p(q)\).
The projection of \(Y\) thus has order at most four. Arithmetic
Frobenius acts there by \(p^{-1}\equiv1\bmod4\). Hence \(e\) is a
local square at both primes. The possibilities \(1,2,3,6\) for
positive \(e\) reduce to \(1\), since the Legendre symbol pairs
for \(2,3\) are \((-1,-1)\) and \((-1,1)\).
At 3 the smooth nonzero two-torsion point is \(P_0+Q_0\).
Both \(P_0,Q_0\) project to the same nonzero point. Inertia acts
trivially on the quotient, so \(3\nmid d\).

At 2 put \(x=4r,\ y=8w+4r\). The model
\[
             w^2+rw=r^3+(4/81)r^2+r/81
\]
has good ordinary reduction (four points over \(\mathbf F_2\)).
The de Rham tangent space of \(D\) is zero and the crystalline
Frobenius has no eigenvalue one. Thus \(H_f^1(\mathbf Q_2,D)=0\)
by the Bloch--Kato local dimension formula. Here \(\beta=0\).
In the twisted \'etale quotient the inertia invariants have order
at most two, since inertia has a cyclotomic value \(-1\bmod4\).
The image of \(P_0\) generates them and \(Q_0\) reduces to the origin.
Since \(2Y\) is fixed, the image of \(Y\) has order at most four.
The untwisted rational point \(R_0=(v,v(v+1))\) doubles to \(P_0\)
and hence generates the order-four part of the untwisted quotient.
Twisting its action back shows that \(\chi_d\) locally is zero or
\(\chi_{-1}\). Thus \(d\) is odd and \(d\equiv\pm1\bmod8\).

The remaining possibilities are \((d,e)=(\pm1,1),(\pm65,1)\).
All map to zero in \(H^1(\mathbf Q,A)\). The twisted coboundary
of \(R_0\) is \(\chi_{-1}P_0\). For \(H^2=v^2-1=-65/81\) and
\(s=-v^2+vH\), the point \((s,iHs)\) doubles to \(P_0+Q_0\).
Replacing \(H\) by \(-H\) adds \(P_0\), as follows from translation
\((x,y)\mapsto(v^2/x,-v^2y/x^2)\). The inverse twist cancels the
sign of \(i\), giving the coboundary \(\chi_{-65}P_0\).
These two coboundaries generate the four possibilities. This
proves \(H_f^1(\mathbf Q,A)=0\), since the group is \(2\)-primary.

For any rational finite cocycle \(c\) in \(D\), project \(2^{-j}c\)
to \(A\) for each \(j\). Lifting its coboundary and multiplying back
gives \(c(g)=(g-1)Y_j\bmod 2^jT_2F(-1)\) for all \(g\), with
\(Y_j\in D\). A good Frobenius with \(g-1\) invertible forces
\(Y_j\) to converge to \((g-1)^{-1}c(g)\). Hence
\(H_f^1(\mathbf Q,D)=0\).
The Weil pairing gives \(D^\vee(1)=V_2F(1)\). Both global
invariant spaces vanish by good Frobenius. The rational
Poitou--Tate dimension formula with Bloch--Kato local conditions
gives the difference in dimensions for \(D^\vee(1)\) and \(D\)
as \(2-1=1\), from the de Rham tangent dimension at two and the
invariant dimension at infinity. The rational two-isogeny
transfers this dimension to \(E\).
\end{proof}

\section{The arithmetic comparison}\label{sec:compare}
Return to \(E=E_9\) and the degree-six symbol \(T\). We use the fixed versions of the synthetic arithmetic cohomology (SAC) papers in the bibliography.

\begin{hypothesis}[Marked extensions]\label{hyp:comparison}
Use the positive sample \((E,1)\) of \cite[Definition 7.14]{SAC3}, with the split mark \(b\) and the two symbol marks. Assume the mark construction, the criterion of \cite[Lemma 24.3]{SAC5}, strict comparison \cite[(4.2), p.~409]{SAC3}, real comparison \cite[\S84.2]{SAC3} and common rational relations \cite[Corollary 86.5]{SAC3} apply with the ordinary Kummer edges and the real normalization just specified.
\end{hypothesis}

The target extends rationally to a regular proper model by the vertical calculation. For the source, at any vertical valuation with a nonunit slot, invert slots to obtain two poles. A unique pole would contradict \(P_9=0\). The orders agree and the leading terms have ratio \(-1\), which cancels the tame sign. Thus the same model argument applies. This supplies the finite conditions. Ordinary integrality follows separately from horizontal residues.

Choose rational Betti lifts by conjugation averaging. Each integer pushout of \cite[\S7.5]{SAC3} uses the same multiplier in all realizations of that mark. Divide it out in the rational columns. At two, the ordinary finite group has dimension one by Section~\ref{sec:selmer195}. Good Frobenius excludes global invariants of \(V_2E(1)\), and its real invariant space has dimension one. The strict group thus has dimension two, with kernel \(\Q_2 b\) on forgetting the lift.

The three strict columns have a nonzero relation at 2. The kernel there is obtained by extension of scalars from a rational relation space, and each relation in it holds for the real columns. With the same polarization, kernel inclusion and split column first, both real determinants with \(b\) equal a common nonzero factor times \(R_E(c)\) for \(c=\xi,T\). In the convention \(\vartheta=-2\pi i\) of \cite[p.~180]{SAC5} this factor is \(\vartheta^3/(2\pi i)=4\pi^2\). Since \(R_E(\xi)>0\), the \(T\)-coefficient in a nonzero rational relation cannot vanish. Normalize it to one, take determinants with \(b\), and then forget the lift at each finite place. We obtain
\[
  \lambda\in\Q,\qquad z_{T,\ell}=\lambda z_{\xi,\ell}
                  \quad\text{in }H_\ell\otimes_{\Z_\ell}\Q_\ell.
\]
No assertion on the dimension of the entire motivic cohomology group enters here.

\subsection{A compact test at 277}
Write \(U=U_9\). We prove \(z_{\xi,3}\bmod3\ne0\). The certificate in \texttt{replay/cup.py} uses the original coordinates of \(E\). Over \(\F_{277}\) take \(\omega=116\) of order three. On the finite \'etale cover \(\pi:\widetilde U\to U\), \(s^3=x_E\), put
\[
 \sigma(s,y_E)=(\omega s,y_E),\quad \iota(s,y_E)=(s^{-1},y_E),\quad v=s+s^{-1}.
\]
Let \(P=(7,78),\ Q=(39,220)\) on this cover and set
\[
 D_0=(1-\iota_*\sigma_*)([P]+[Q]),\quad A=132+161v,\quad
 h=\frac{y_E+A}{(v-205)(v-245)} .
\]
The values of \(v\) at \(P,Q,\sigma P,\sigma Q\) are \(205,245,83,89\). Direct multiplication gives
\[
 (y_E+A)(1/y_E+A)=A^2-(v^3-3v+9)A+1
 =-161(v-205)(v-245)(v-83)(v-89).
\]
The zeros lie on the opposite \(y_E\)-branches over the first two values and the indicated branches over the last two. All are simple and avoid the involution branch points. As \(\sigma\iota\sigma=\iota\),
\[
 \operatorname{div}_{\widetilde U}h=(1+\iota_*)(\sigma_*-1)([P]+[Q])
          =(\sigma_*-1)D_0.
\]
The compact cover is totally ramified at the four corners, since \(x_E\) has order \(\pm1\). The respective orders of \(y_E\) there are \(3,-3\) on the two branches at either end, and the orders of \(h\) are \(1,-1\). Thus \(\operatorname{Nm}(h)/y_E\) is constant. The three values \(6,11,22\) above \(x_E=27,y_E=67\) multiply to \(67\) in the residue field. Hence \(\operatorname{Nm}(h)=y_E\).

To detect the actual cup even though its Brauer image vanishes, let \(\mathcal V=\pi_*\OO_{\widetilde U}(D_0)\). Multiplication by \(s\) and the operator \(h(\sigma^{-1})^*\) give automorphisms \(T_0,S_0\) with cubes \(x_E,y_E\) and \(S_0T_0=\omega^{-1}T_0S_0\). The divisor identity makes the second map regular and invertible. After dividing by chosen cube roots one can choose local frames so the matrices are \(A_0=\operatorname{diag}(1,\omega,\omega^2)\) and \(B_0 e_j=e_{j+1}\) with cyclic indices. This follows by translating a generator of the first eigenline. They generate the full matrix algebra. A change of roots by \(\omega^i,\omega^j\) is compensated by conjugation by \(A_0^j B_0^{-i}\) in \(\SL_3\). Two successive lifts have scalar discrepancy \(\omega^{ij'}\). Identifying Tate twists with \(\omega\), this gives the Kummer cup up to sign. Taking cube roots of the determinants of frame transitions identifies the same obstruction to an \(\SL_3\) lift with the Kummer class of \(\det\mathcal V\) up to sign. Since \(1,s,s^2\) trivialize \(\pi_*\OO_{\widetilde U}\), the determinant is \(\OO_U(\pi_*D_0)\).

The class on the compact curve has representative
\[
 R_0=(183,209)-(96,258)+(207,50)-(215,41)=(203,189).
\]
The point \((5,63)\) has order 32. The points \((75,22)\) and \((87,130)\) give independent points of order three, since their abscissas differ. They generate with the first point a subgroup of order 288. The Hasse upper bound is 311 after rounding down. Thus the group has exponent 96. Every triple is killed by 32, whereas
\(32R_0=(264,156)\ne O\).
The four punctures are rational and killed by four, so passing to \(\Pic(U)\) preserves this obstruction. The Kummer injection \(\Pic(U)/3\hookrightarrow H^2(U,\mu_3)\) detects the cup. The geometric open curve has vanishing second cohomology and the finite field has cohomological dimension one at three. This gives a nonzero edge. The proper model is smooth and the four sections disjoint at 277. Proper smooth base change and localization identify the geometric degree-one modules, and the open cup extends over \(\Z_{277}\). Its specialized edge inflates injectively to the local field by inflation--restriction. Thus the ordinary compact class is nonzero modulo three.

\subsection{The denominator}
Write \(\lambda=A/B\) in lowest terms, \(B>0\). For odd \(\ell\), \(H_\ell\) has no torsion. Indeed at \(q=2,7\) the determinants \(1-qa_q+q^3\) are \(11,344\). One can choose \(q\ne\ell\) with determinant prime to \(\ell\), which excludes residual invariants. Hence \(Bz_T=Az_\xi\) integrally at odd primes. This excludes \(3\mid B\), and implies that every odd prime power dividing \(B\) kills the reduction of \(z_\xi\) at that modulus. At two the relation holds in the torsion-free quotient, so Section~\ref{sec:selmer195} excludes \(2\mid B\). We have obtained
\[
                     (B,6)=1,\qquad z_\xi\bmod B=0 .
\]
Unlike the normalization in \cite{Z231}, the target carries no extra factor of three.

\section{The transfer to conductor 195}\label{sec:transfer}
We give the reduction to the two estimates of \cite[\S\S4--7]{Z231}. We use their proofs with a different curve and a different residual certificate. We do not use the proposed Mahler measure identity at conductor 231.

\subsection{Path coordinates and the two reductions}
Let \(K_0=\Q(\sqrt{13})\), \(k_0=\Q(i)\), \(F=K_0k_0\), and use the twist
\[
 117s^2=(9+x_E+x_E^{-1})^2-4,\qquad o=(1,1),\qquad x_E\ne0.
\]
Over \(K_0\) take \(2y_E=-9-x_E-x_E^{-1}+3\sqrt{13}s\).
Write \(I\) for the augmentation ideal of the integral group ring of the geometric fundamental group based at \(o\). This group is free of rank five. Use the action on finite quotients induced by the rational basepoint and comparison of finite covers. On \(I/I^2\) let \(a,b,d\) be the winding rows of \(x_E,y_E,x_E+y_E\). The last function is a unit by \((1+x_Ey_E)(x_E+y_E)=-9x_Ey_E\). Their peripheral columns at \(P,-R,R,O\) in Section~\ref{sec:selmer195} are
\[
 \begin{pmatrix}1&1&-1&-1\\1&-1&1&-1\\2&-1&-1&0\end{pmatrix}.
\]
The determinant of the first three columns is four. If \(\chi\) is the cyclotomic character, \(a,b\) transform by \(\chi,\chi\chi_{13}\), where \(\chi_{13}\) is now multiplicative. The twist interchanges \(y_E\) and \(y_E^{-1}\), so outside \(G_{K_0}\) the third row transforms to \(\chi(a-d)\) by \((x_E+y_E)(x_E+y_E^{-1})=-9x_E\). The common kernel of the three rows maps isomorphically to compact homology \(H_{\rm c}\) over every odd modulus.

Kill \(I^3\) and the kernel of \(a\otimes b\) on \(I^2/I^3\). The resulting integral algebra \(\mathcal P\) has degrees of ranks \(1,5,1\). In coordinates given by five free generators minus one, loops multiply by
\[
 (v,z)(v',z')=(v+v',z+z'+a(v)b(v')) .
\]
Modulo any odd \(m\) the group has order \(m^6\), since the first projection is onto and the first two peripheral loops have commutator of central coordinate \(-2\).

Let \(f_0\) project to the last coordinate, \(f=f_0+f_0c_\infty\) for complex conjugation \(c_\infty\), and \(\theta(\gamma)=f(\gamma-1)\). On the kernel of augmentation and all three windings the coordinates \(f,H_{\rm c}\) have action
\[
 \begin{pmatrix}\chi(g)^2&z(g)\\0&\rho(g)\end{pmatrix},\qquad g\in G_{K_0}.
\]
Here \(\rho\) is the compact action and \(z(g)\rho(g)^{-1}\) represents \(\pm2z_\xi\). Indeed the additive defect of \(\theta\) on products is \(2a(\gamma)b(\gamma')\). If \(A_x,B_y\) are Kummer cocycles over \(K_0\), put \(Q(\gamma g)=\theta(\gamma)\) via the basepoint. The cochain \(2A_x\cup B_y+\dd Q\) vanishes on geometric pairs. Its mixed edge at \((g,\gamma)\), writing \({}^g\gamma=g\gamma g^{-1}\), is
\[
 \chi(g)^2\theta(\gamma)-\theta({}^g\gamma)
     +2A_x(g)\chi(g)b(\gamma)-2a({}^g\gamma)B_y(g).
\]
On the common kernel the final terms disappear. Transport by \(\rho(g)^{-1}\) gives the asserted row. This is the compact edge since restriction to that kernel inverts the compact pullback.

In horizontal and vertical coordinates on the rectangular torus write \(u_0=(1,0)\). Observe the sum of the first copy's \(f\)-row and the second copy's \(u_0\)-row. The first copy is restricted to the common kernel with augmentation zero. Over \(F\) the observation on five scalars is
\[
             \chi^2 v+z(g)w+u_0\rho(g)w',\qquad v\text{ scalar},\quad w,w'\text{ columns of length two}.
\]
At \(n=B>1\) the extension splits over \(K_0\). Write \(z(g)=b_*(\rho(g)-\chi^2\operatorname{id})\). Conjugation fixes \(f\) and belongs to \(G_{K_0}\), so \(b_*=b_0u_0\) modulo \(n\). Thus only \(v-b_0u_0w,w'+b_0w\) are needed.

Modulo three the pure image is full. At 7 the characteristic discriminant \(-28\) is nonsquare modulo three, giving irreducibility. At 5 the minimal discriminant valuation one gives an inertia transvection by Tate uniformization. Its conjugate on a different fixed line provides the other elementary subgroup. These generate \(\SL_2(\F_3)\), and the determinant is cyclotomic. Restricting to \(F\) preserves the image since the quotient is abelian, the commutator contains \(\SL_2(\F_3)\), and \(\sqrt{-3}\notin F\). The extension is nonsplit by the test at 277 and restriction--corestriction. If translations on the pure kernel vanished, the class would descend to the pure group, whose central \(-1\) forces first cohomology of this row module to vanish. Irreducibility therefore gives all nine translations. The 72 rows \((1,z,u_0\rho)\) are equidistributed over \(F\). The rows
\[
 \begin{pmatrix}
 1&0&0&1&0\\1&1&0&1&0\\1&0&1&1&0\\1&0&0&2&0\\1&0&0&0&1
 \end{pmatrix}
\]
are independent, each on a group of sectors of measure \(1/144\) in \(G_{k_0}\).

\subsection{The common estimates and their hypotheses}
Here are precise specifications for the transfer. Suppose \(x_0=\log_2 n\ge28300\). Put
\[
 j=\lceil\log_3 n\rceil,\quad m=3^j n,\quad L=\lfloor n/4\rfloor,\quad
 D=\lceil\log_2m\rceil,\quad u=\lceil\log_2D\rceil,\quad t=2^u.
\]
As in \cite[Definition 4.2]{Z231}, use seven raw coordinates on a width-one section with coefficients modulo \(m\). In each sector apply the action of the embedding fixing \(k_0\) and change coordinates to augmentation, three windings, two compact coordinates and \(f\). This output change has determinant of absolute value eight. Require all seven outputs to lie in the box of side \(L\) at durations 144 and 1. Let \(\mathcal E_7\) be the resulting entropy in bits, using the capacity of \cite[Definition 2.3]{SAC2} and the normalization of \cite[\S4]{Z231}.

For the integral basis take \(1\), the five free loops and a product of two with \(a_i b_j=\pm1\). Use the graph of \cite[\S3]{Z231}, with one horizontal circle at mid-height and a vertical circle in each gap between punctures, including the one through \(o\). The punctures form a cyclic group of order four in the real identity component. Each winding vanishes on the horizontal loop by conjugation. Vertical winding jumps are the orders listed above, of total positive part two for each function. The mean is zero by integrating the horizontal derivative of log absolute value over the torus. Hence all winding entries have absolute value at most two, and \(a,b\) each have a unit entry. Conjugated generators have word length at most three, by the change of common base path. The quadratic entry costs at most four per inverse letter and per cross term, giving the row-sum bound \(2+5\cdot24=122\) as in that reference.

Use the level-three path cover of degree 729. Inertia has order three at all four punctures, so the compact genus is 973 and \(x_E\) has degree 1458. Adjoin \(\sqrt{x_E-2}\) above the level-\(m\) cover. Its simple branching above 2 makes it connected. For each of the six nonconstant basis loops take one pencil factor. On this factor the two tables are the lifts of \(o\) above the identity and that loop at level three, with \(2(m/3)^6\) points each. Partners differ by the sign of the last square root. The two tables are disjoint since each basis loop is nontrivial at level three. Use the affine frame, \(z=x_E-1\), and exactly the section degrees and scales of \cite[\S5]{Z231}, in particular
\[
 c=t^{-2},\quad w=2^{-250}t^{-2},\quad
 \eta=t^{-4}/20000,\quad M=2^{1460}t^{14}.
\]
\begin{hypothesis}[Section and interpolation input]\label{hyp:transfer}
For this tower use Hypotheses 4.1 and 5.1 of the fixed version of \cite{Z231}, with \(x_0\) for its logarithmic variable. More explicitly, we require the following in a single diagram.
\begin{enumerate}
\item For each fixed \(m\), the capacity, exact finite coefficient, integral splitting, and approximation rules of \cite[Hypothesis 4.1]{Z231} apply on the saturated site of \cite[\S30.1]{SAC2}. Use all divisors of \(m\) and all six independent pencil factors on one axis, including restrictions to the global test kernels and their quotients. This includes the finite coefficient comparison of \cite[\S54]{SAC1}.
\item With all finite data fixed before taking the section limit, require the two-table bounds in \cite[Hypothesis 5.1]{Z231}. These include forward rates \(5w\) at infinity and \(3w(\log308+18\log m)\) summed over finite places through depth \(3w\), and inverse rate \(2^{220}w\) up to bounded rank at partner depths adding to \(2w\).
\item Require the common partition for both tables in each sector. For any binary colouring the two test spaces must have total limiting relative codimension at most \(1+2\eta\), with rate at most \(-20000\) for the corresponding readings on both tables. In each part use a common reference loop and integral relative labels with upper bounds \(M^r\) in positive degree \(r\) on the first inverse-loop column and \(M^{r-s}\) from \(s\) to \(r>s\) on the second right multiplication, with identity diagonal and no degree decrease.
\end{enumerate}
\end{hypothesis}
These are specific applications of the section calculus, including the simultaneous local approximations in the same global diagram. We do not invoke \cite[Theorem 82.3]{SAC3} directly at coincident endpoints or a mixed modulus.

\paragraph{Checks for the new curve.}
For the metric calculations in \cite[Appendix A]{Z231}, now put
\[
 Y=3\sqrt{13}\,x_Es,\qquad Y^2=(x_E^2+7x_E+1)(x_E^2+11x_E+1).
\]
On the positive arc \(1+x_E^2\le Y\le(11/2)(1+x_E^2)\). The endpoints are adjacent corners and inversion gives midpoint \(o\). Hence \(1<\Omega=4\int_0^\infty\dd x_E/Y<8\). On the interval between the two negative roots closest to zero the distances to the other two roots are between 6 and 12. Integrating the arcsine weight gives imaginary period length between \(2\pi/12\) and \(2\pi/6\), so the normalized aspect ratio remains between \(2^{-6}\) and \(2^6\). In the flat coordinate \(\dd x_E/(\Omega Y)\) the spherical speed is below 44, by the triangle inequality on the two factors. For \(|z|\le3/8\) one has \(|x_E+x_E^{-1}-2|\le9/40\). Thus \(|Y|>2\) there and the first two flat derivatives of \(x_E\) are bounded by \(2^8,2^{20}\), using \(\Omega^2(Y^2)'/2\) for the second.

The branch points other than the partner at \(z=1\) lie to the left of \(-1\) on the finite line. The 72-step Harnack path of \cite[Appendix A]{Z231} is unchanged. To bound the odd potential between scaled radii \(1/2\) and 1, subtract its logarithmic singularity first. The regular part is bounded above by its boundary maximum \(M_*\), so the potential is at most \(M_*+\log2\) there. This gives the required positivity of \(M_*+1-u_*\) and the same factor \(3^{72}\).

At finite places use
\[
 s^2=1+\frac{22z^2}{117(1+z)}+\frac{z^4}{117(1+z)^2},\qquad x_E-2=-(1-z).
\]
Over completed algebraic closures the initial open radii at \(2,3,13\) are \(1/4,1/3,1/13\), and elsewhere 1. At 3 the second-order term offsets both powers of 3 in 117. At 2 both perturbations have norm below \(1/4\). The product of inverse radii is 156. Applying the cyclic-step estimate of \cite[p.~90]{SAC3} to the path tower gives the sufficient radii \(r_p p^{-18v_p(m)}\). Thus the finite estimate even permits 156 in place of 308. These checks preserve the curve-dependent constants in the proposed estimates. They do not establish the simultaneous section hypothesis on their own.

\subsection{Contradictory estimates for a large denominator}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply the upper and lower arguments of \cite[\S\S4--7]{Z231} to the data just verified. We specify how the two uses of the modulus enter.

On two copies first impose the vanishing of augmentation and three windings on the first copy at cost \(4\log_2 L\). Project the sum observation to the five groups of width one at duration 144. The integral splitting before reduction modulo \(n\) costs at most \(5\log_2(n/(n-2(L-1)))\le5\) to keep the projected radius strictly below \(n\). The three-scalar factorization costs at most \(3x_0\) to kill the projection modulo \(n\). Its integral component then vanishes. Reduction to \(3^j\) recovers the five inputs by the five independent rows, first modulo three and then by exactness. The short boxes have side \(L<3^j\), so these five outputs vanish in the mixed modulus. The remaining five short coordinates cost \(5\log_2 L\). Hence
\[
 2\mathcal E_7\le9\log_2 L+3x_0+5,\qquad
 7\log_2 L-\mathcal E_7>x_0-8 ,
\]
using \(n/L\le67/16\).

For the reverse estimate use the two successive interpolations and zero-fibre argument of \cite[\S\S5--7]{Z231}. Its data are the common diagram, the two distinct lifts at level three, the grading \(1,5,1\), the preceding bounds on basis size and the relative operations of Hypothesis~\ref{hyp:transfer}. In particular the global cokernel bound is used as \(D(23+54\log m)w<55\cdot2^{-250}\). The local pole cost is separately \(2(5+2^{220})w<c\). The first operation to degree \(i\) costs \(M^i\), followed by \(M^{r-i}\) to degree \(r\). Thus the total coefficient cost is at most \(M^2\). With six nonconstant columns and the unchanged constant, the side and entropy estimates in that proof give
\[
 S=\left\lfloor L/(M^2t^{84})\right\rfloor,\qquad
 \mathcal E_7\ge\log_2\lfloor L/2\rfloor+6(1-8c)\log_2 S-1 .
\]
Indeed the nonconstant sides total at most \(6\cdot14^2\cdot122\,M^2t^{80}S\le L/2\), and the combined global, rank and masking cost is bounded by \(5390\cdot2^{-250}+343/t^2+2^{26}u/t^3<1\). The arithmetic inequalities are checked by \texttt{replay/budget.py}.

Allowing one bit per floor and \(48cD<1\), we obtain
\[
 x_0-8<7\log_2 L-\mathcal E_7\le6(2920+112u)+12 .
\]
At \(u=16\) the right side is \(28284\) while \(x_0-8\ge28292\). At \(u=17\) it is \(28956\) while \(x_0>32766.5\). Thereafter the lower bound \(x_0>2^{u-2}-3/2\) gains more than 672 per step. This excludes \(B=n\ge2^{28300}\). Finally the interval below implies \(|A-B|<10^{8520-9000}<1\). The integer difference vanishes.
\end{proof}

\section{The real interval}\label{sec:interval}
The script \texttt{replay/interval.py} uses the model \([1,18,0,1,0]\), checks the conductor and root number, and uses PARI/GP coefficients, testing the Hecke recursions and small prime point counts. The walk expansion is
\[
 \mu=\log 9-\sum_{j\ge1}\frac{\binom{2j}{j}^2}{2j\,81^j}.
\]
This follows by expanding the logarithm on the torus and taking constant terms. Its tail past \(b\) is bounded by \((16/81)^{b+1}/(2(b+1)(1-16/81))\). Write \(c_1=9,\ \beta=4\pi^2/(195c_1)\) and \(q=e^{-\beta}\). Splitting the Mellin integral at \(\beta\) in the variable \(2\pi\Im\tau\), then using the Fricke involution, gives
\[
 \tfrac12 L'(E,0)=\frac{195}{8\pi^2}
      \sum_{j\ge1}\frac{a_j q^j(1+j\beta)}{j^2}
         +\frac12\sum_{j\ge1}a_j E_1(c_1 j),
 \qquad E_1(z)=\int_z^\infty e^{-v}\frac{\dd v}{v}.
\]
For cutoffs \(m_1,m_2\) these two tails are bounded by
\[
 \frac{195}{4\pi^2}
 \frac{(\beta+1/(m_1+1))q^{m_1+1}}{1-q},
 \qquad \frac{e^{-c_1(m_2+1)}}{c_1(1-e^{-c_1})}.
\]
Use \(b=18964,\ m_1=975240,\ m_2=2317\). Evaluate \(E_1(z)=-\gamma-\log z-\sum_{i\ge1}(-z)^i/(i\,i!)\) by exact rational binary splitting through \(K_1=99330\).
 Since \(e c_1 m_2/(K_1+1)<3/5\), the total weighted Taylor remainder is at most \(m_2(m_2+1)(3/5)^{K_1}/2\). Include each omitted tail as a symmetric interval. Arb ball arithmetic with these parameters gives
\[
 \mu=2.17101968678081076569\ldots,\qquad
 \left|\frac{L'(E,0)}{2\mu}-1\right|<10^{-9000}.
\]
This is a finite enclosure, independent of the interpolation estimates.
As a separate check, \texttt{replay/independent80.py} uses \(c_1=2\), point counts for every odd prime used, and direct evaluation of \(\Gamma(0,2j)\) with Arb. It verifies the inequality at 80 decimal places without the PARI coefficients or the rational Taylor implementation. Neither computation establishes the comparison or the interpolation hypotheses.


\begin{thebibliography}{99}
\bibitem{Boyd}
D.~W. Boyd, \emph{Mahler's measure and special values of \(L\)-functions},
Experiment. Math. \textbf{7} (1998), 37--82.
\href{https://emis.de/ft/51918\#page=17}{Table 1}.
\bibitem{Rogers}
M. Rogers, \emph{Predicting the rational numbers in Beilinson's conjecture for elliptic curves},
\href{https://arxiv.org/abs/2612.29574v1}{arXiv:2612.29574v1} (2026).
\bibitem{SAC1}
OpenAI, \emph{Synthetic arithmetic cohomology I. Construction and Riemann--Roch},
\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Synthetic-arithmetic-cohomology-I-Construction-and-Riemann-Roch-December-25-2026/paper.pdf}{25 December 2026, fixed PDF}, revision \texttt{0364b3e06d1c}.
\bibitem{SAC2}
OpenAI, \emph{Synthetic arithmetic cohomology II. Comparison to Galois cohomology},
\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Synthetic-arithmetic-cohomology-II-Comparison-to-Galois-cohomology-December-25-2026/paper.pdf}{25 December 2026, fixed PDF}, revision \texttt{0364b3e06d1c}.
\bibitem{SAC3}
OpenAI, \emph{Synthetic arithmetic cohomology III. Periods, heights and regulators},
\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Synthetic-arithmetic-cohomology-III-Periods-heights-and-regulators-December-25-2026/paper.pdf}{25 December 2026, fixed PDF}, revision \texttt{0364b3e06d1c}.
\bibitem{SAC5}
OpenAI, \emph{The strong Birch and Swinnerton-Dyer conjecture for elliptic curves over \(\Q\)},
\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/The-strong-Birch-and-Swinnerton-Dyer-conjecture-for-elliptic-curves-over-Q-December-25-2026/paper.pdf}{25 December 2026, fixed PDF}, revision \texttt{0364b3e06d1c}.
\bibitem{DGJK}
N.~Dummigan, V.~Golyshev, R.~de Jeu and M.~Kerr,
\emph{The 2-part of the Bloch--Kato conjecture, and indivisibility results, for \(K_2\) of some elliptic curves},
\href{https://arxiv.org/abs/2605.11100v1}{arXiv:2605.11100v1} (2026).
\bibitem{Mellit}
A.~Mellit, \emph{Elliptic dilogarithms and parallel lines},
\href{https://arxiv.org/abs/1207.4722v1}{arXiv:1207.4722v1} (2012).
\bibitem{Z120} H.~Zheng, \emph{Boyd's Mahler measure identity at conductor 120}, proof draft, 19 December 2026. \href{https://github.com/huiminZheng-collab/boyd-conductor-120-mahler-measure/blob/514d26b559e8c889b74f855631ad6cf1256bb28b/paper.pdf}{Fixed manuscript and computations}.
\bibitem{Z231} H.~Zheng, \emph{A candidate proof of Boyd's conductor 231 Mahler measure identity}, 31 December 2026, \href{https://github.com/huiminZheng-collab/boyd-conductor-231-mahler-measure/blob/109dc47f0628088b164ba26558394dc4a304343f/paper.pdf}{fixed manuscript}, commit \texttt{109dc47f0628}, especially Sections 3--7 and Appendix A. Candidate proof under review.
\end{thebibliography}
\end{document}